\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\Fp}{\mathbb F_p}
\newcommand{\mathscr}[1]{\mathfrak{#1}}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={The Franel supercongruence and the second solutions of Zagier's recurrences},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[The Franel supercongruence]{The Franel supercongruence and the second solutions of Zagier's recurrences}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
We determine, modulo $p^3$, the normalized coefficient $p^2W_p$ of the companion solution for each of Zagier's six second-order recurrences. In the Franel case we prove that the third digit vanishes. Comparing poles on the modular curve allows us to deduce the corresponding identities for the other two branches of level six and settle the two conjectures concerning the corrections in \cite{PG07}. The argument also applies to the square lattice. Two direct proofs cover the trinomial and Apéry cases. We express the nonzero residues as explicit multiples of harmonic sums and of special $p$-adic values attached to characters of conductors three and four.
\end{abstract}
\maketitle
\section{The main result}
Given $(a,b,c)$, consider for $n\ge2$ the recurrence
\[
 n^2Y_n=(a n(n-1)+b)Y_{n-1}-c(n-1)^2Y_{n-2}.
 \tag{1}
\]
Fix a prime $p\ge5$. The usual solution $U$ has $U_0=1$, $U_1=b$. We define the \emph{companion solution} to be the solution $W$ with $W_0=0$, $W_1=1$. For the six integer triples in the table, $(n!)^2W_n$ is an integer by induction. Thus $W_n\in\Zp$ if $0\le n<p$, and $p^2W_p\in\Zp$. We use Zagier's letters with the signs in the table. Write
\[
 S_m=\sum_{j=1}^{\lfloor p/m\rfloor}j^{-2}\pmod p,\quad
 \eta_3=\left(\frac{-3}p\right),\qquad \eta_4=\left(\frac{-1}p\right).
\]
\begin{thm}\label{principal}
For each row of the table, $\lambda\,p^2 W_p\equiv1+p^2 e\pmod{p^3}$. The symbol $p^2 e$ denotes any lift of $e\in\mathbb F_p$ multiplied by $p^2$.
\end{thm}
\begin{center}
\begin{tabular}{llll}\toprule
Row and family & $(a,b,c)$ & $\lambda$ & $e$\\\midrule
A \quad Franel & $(7,2,-8)$ & $1$ & $0$\\
B \quad Trinomial & $(9,3,27)$ & $\eta_3$ & $S_3/3$\\
C \quad Level six & $(10,3,9)$ & $\eta_3$ & $S_3/3$\\
D \quad Apéry & $(11,3,-1)$ & $1$ & $0$\\
E \quad Square lattice & $(12,4,32)$ & $\eta_4$ & $S_4/4$\\
F \quad Level six & $(-17,-6,72)$ & $\eta_3$ & $5S_3/6$\\\bottomrule
\end{tabular}
\end{center}
\markbox{In the notation $\kappa_p=4 S_3$, the corrections for C and F are exactly $\kappa_p/12$ and $5\kappa_p/24$. The equalities B$=$C and A$=$D hold for $p^2W_p$ modulo $p^3$, with the correction vanishing in both A and D. The sequences are distinct.}

\section{Franel numbers and the defect of the finite deformation}
In A we have $U_n=\sum_{k=0}^n\binom nk^3$. We prove the congruence that serves as the starting point at level six.
\begin{thm}\label{franel}
For $p\ge5$, the Franel companion solution satisfies
\[
 \boxed{p^2W_p\equiv1\pmod{p^3},\qquad W_{p-1}\equiv0\pmod p.}
\]
\end{thm}
\begin{proof}
Let $J_n(T)$ be the solution of (1) for A with $n$ replaced by $n+T$, starting at $n=1$ with $J_{-1}=0,J_0=1$. We have the exact identity
\[
 J_{p-1}(-p)=p^2W_p.
\]
Multiplying $J_n(T)$ by $\prod_{j=1}^n(j+T)^2$ gives a tridiagonal determinant with diagonal entries $7(j+T)(j-1+T)+2$ and product of the two entries on the edge $j-1,j$ equal to $-8(j-1+T)^4$. For $n=p-1$, $T=-p$, reversing the order gives the determinant for $(p!)^2W_p$ with indices $2,\ldots,p$. Indeed, $j\mapsto p+1-j$ turns the diagonal factor into $7j'(j'-1)+2$ with $j'=p+1-j$ and the product along the edge into $-8(j')^4$. Expansion along the last row gives the recurrence for the determinant. The product removed is $((p-1)!)^2$.

Define $f_n(T)=\sum_{k=0}^n\binom{n+T}k^3$. For $0\le n<p$ we claim that in $\Zp[[T]]$
\[
 f_n(T)=J_n(T)+4T^2W_n+O(T^3). \tag{2}
\]
For $n=0,1$ this follows by expansion, since $J_1(T)=7T/(1+T)+2/(1+T)^2=2+3T-T^2+O(T^3)$. If $z=n+T$, $n\ge2$, put
\begin{align*}
 P_z(k)&=4k^3+(6-18z)k^2+(27z^2-15z)k+z^2(10-14z),\\
 G_z(k)&=\frac{k^3P_z(k)}{z^3(z-1)}\binom zk^3 .
\end{align*}
Direct multiplication gives
\[
 z^2\binom zk^3-(7z(z-1)+2)\binom{z-1}k^3
 -8(z-1)^2\binom{z-2}k^3=G_z(k+1)-G_z(k).
\]
On summing over $0\le k\le n$, the tails of the two lower rows are $O(T^3)$. At $G_z(n+1)$ we cancel $(n+1)^3$ against the factorial before estimating, even if $n=p-1$. The factor $(z-n)^3$ remains. The second-order coefficient of the difference of the two solutions satisfies (1). This proves (2), which for $T=0$ also verifies the Franel recurrence.

Since $f_{p-1}(-p)=\sum_{k=0}^{p-1}(-1)^k=1$, evaluating (2) gives
\[
 1\equiv p^2W_p+4p^2W_{p-1}\pmod{p^3}. \tag{3}
\]

To finish we need $U_p\equiv2\bmod p$ and $U_{p-1}\equiv8^{p-1}\bmod p^3$. The first equality is immediate. For the second, take $x_k=(-1)^k\binom{p-1}k$ and $L(y)=\sum_{k=0}^{p-1}(-1)^ky_k$. If $h=(p-1)/2$, we have $L(1)=1$, $m=L(x)=2^{p-1}$ and
\[
 L(x^2)=(-1)^h\binom{p-1}h\equiv4^{p-1}=m^2\bmod p^3
\]
by Vandermonde's identity and Morley's classical congruence. Since $x_k\equiv m\equiv1\bmod p$, expanding $L((x-m)^3)\equiv0$ gives $L(x^3)\equiv m^3$.

The recurrence gives the Casoratian $n^2(W_nU_{n-1}-U_nW_{n-1})=c^{n-1}$. Applying it with $n=p$ and $c=-8$ yields
\[
 p^2W_p\equiv1+2p^2W_{p-1}\pmod{p^3}.
\]
Together with (3), and since $6$ is a unit, this proves both assertions.
\end{proof}

\section{Translations of periods and source terms}
We work with families C and E and translations indexed by $k$. In C we use $k=0,1,9$ for rows C, A and F, respectively. In E we use $k=0,4$. Let
\[
 f(t)=1-at+ct^2,\quad D=t f(t),\qquad
 \mathcal L=\partial_t D\partial_t+(ct-b),\qquad \Theta=\sum_{n\ge0}U_nt^n.
\]
The notation $\partial_tD\partial_t$ means $y\mapsto(Dy')'$. The moment equation is $\mathcal L\Theta=0$. For $z_k=t/(1-kt)$, the translations have parameters
\[
 (a_k,b_k,c_k)=(a-3k,b-k,c-2ak+3k^2).
\]
We write $U_{k,n},W_{k,n}$ for the solutions of (1) with these parameters and $w_k(z)=\sum_{n\ge1}W_{k,n}z^n$. Substitution gives
\[
 \sum_{n\ge0} U_{k,n}z_k^n=(1-kt)\Theta,\qquad
 \mathcal L\left(\frac{w_k(z_k)}{1-kt}\right)=\frac1{1-kt}. \tag{4}
\]
Indeed, $k(k^2-ak+c)=0$ and $\mathcal L_k w_k=1$. Multiplying the transformed equation by $1-kt$ verifies (4). The translated particular solution retains a source term that depends on the center.

We work in the modular coordinate $q=e^{2\pi i\tau}$. The variable $t$ has leading term $q$ and satisfies $\delta t=D\Theta^2$ with $\delta=q\,d/dq$. Indeed, if $y=\Theta I$, the homogeneous equation gives $\Theta\mathcal L y=(D\Theta^2 I')'$. Since $\delta=D\Theta^2\partial_t$, we obtain $\delta^2 I=D\Theta^3\mathcal L y$. By (4)
\[
 \delta^2\left(\frac{w_k(z_k)}{(1-kt)\Theta}\right)=g_k,\qquad
 V=f\Theta^3,\qquad g_k=\frac{tV}{1-kt}. \tag{5}
\]

\section{Eisenstein convolutions}
Write $m=3$ for C and $m=4$ for E. Let $\psi$ be the nontrivial character modulo $m$. We use the parametrizations of Zagier and Beukers \cite{zag,beu}. With $\eta_j$ denoting the Dedekind eta function at $j\tau$, they are
\[
 \begin{array}{c|cc}
 &t&\Theta\\ \hline
 \Gamma_0(6)&(\eta_1\eta_6^2/(\eta_2^2\eta_3))^4&
 \eta_2^6\eta_3/(\eta_1^3\eta_6^2)\\[1mm]
 \Gamma_0(8)&(\eta_1^2\eta_4\eta_8^2/\eta_2^5)^2&
 \eta_2^{10}/(\eta_1^4\eta_4^4)
 \end{array}
\]
In both cases $t$ and $\Theta$ parametrize the period as in \cite{zag,beu}. We specify the divisors used below. For a quotient $\prod_{d\mid N}\eta_d^{r_d}$ the order at a cusp of denominator $j\mid N$, with respect to its local parameter, is
\[
 \frac{N}{24j\gcd(j,N/j)}\sum_{d\mid N}\frac{r_d\gcd(d,j)^2}{d}.
\]
The four cusps have denominators $1,2,N/2,N$. In that order the vectors of orders of $t$ and $\Theta$ are $(0,-1,0,1)$ and $(0,1,0,0)$. The eta functions have no interior zeros. Thus $t$ is a coordinate, $\Theta$ has weight one and character $\psi$, and its only zero is at $t=\infty$. The only possible pole of the modular function $\delta t/(t\Theta^2)$ is a pole of order at most two there. The first three terms in the coordinate $t$ give $1-at+ct^2$. This proves $\delta t=D\Theta^2$ and locates the two remaining cusps at the roots of $f$.

Let $A(q)=\sum_{n\ge1}A_nq^n$, $B(q)=\sum_{n\ge1}B_nq^n$, where
\[
 A_n=\sum_{d\mid n}\psi(n/d)d^2,\qquad B_n=\sum_{d\mid n}\psi(d)d^2 .
\]
We use the subscript $[2]$ for the substitution $q\mapsto q^2$. We have
\begin{center}
\begin{tabular}{cccc}\toprule
$m$ & $V$ & $g_0$ & $g_{b_*}$\\\midrule
3 & $1-B-8B_{[2]}$ & $A-8 A_{[2]}$ & $B-B_{[2]}$\\
4 & $1-4B_{[2]}$ & $A-8 A_{[2]}$ & $B-B_{[2]}$\\\bottomrule
\end{tabular}
\end{center}
Here $b_*=1$ in C and $b_*=4$ in E. In C we also have $g_9=A+A_{[2]}$. The expressions in (5) are holomorphic of weight three, since $V$ vanishes at the roots of $f$ and has a simple zero at $t=\infty$, which also suffices for $g_0$. The Sturm bound suffices to verify the table. It is three at both levels, since $[\mathrm{SL}_2(\mathbb Z):\Gamma_0(N)]=12$. The series $A$ and $B-1/9$ for $m=3$, or $A$ and $B-1/4$ for $m=4$, are the corresponding Eisenstein series. In degrees one through three, $V$ has coefficients $(-1,-5,-1)$ and $(0,-4,0)$, respectively.

Write $c_{k,n}=[q^n]g_k$, $v_j=[q^j]V$. The Eichler integral $I_k=\sum_{n\ge1}c_{k,n}q^n/n^2$ satisfies $w_k(z_k)=(1-kt)\Theta I_k$ by (5). Changing variables in the residue that extracts $W_{k,p}$ gives
\[
 W_{k,p}=[q^p](q/z_k)^p V I_k,\qquad
 p^2 W_{k,p}\equiv c_{k,p}+p^2\sum_{n=1}^{p-1}\frac{c_{k,n}v_{p-n}}{n^2}
 \pmod{p^3}. \tag{6}
\]
Indeed, the Jacobian is $\delta z_k/z_k=f\Theta^2/(1-kt)$ and cancels the factor $1-kt$ in the companion solution. Moreover, $(q/z_k)^p\equiv1\bmod(p,q^p)$. For the term $n=p$ we use only its exact constant coefficient.

\section{\texorpdfstring{Lifting to weight $p-2$}{Lifting to weight p-2}}
In what follows we reserve $E,F$ for Eisenstein forms, distinct from the row labels in the table. With the characters of \S{}4, set
\begin{align*}
 E(q)&=e_m+\sum_{n\ge1}\sum_{d\mid n}\psi(d)d^{p-3}q^n,\\
 F(q)&=\sum_{n\ge1}\sum_{d\mid n}\psi(n/d)d^{p-3}q^n,\qquad
 e_m=-\frac{B_{p-2,\psi}}{2(p-2)} .
\end{align*}
These are the holomorphic series of weight $p-2$ and character $\psi$ at level $m$. Indeed, $p-2\ge3$ is odd and $\psi$ is primitive and odd. By the generalized Bernoulli formula and reflection,
\[
 e_m=-\frac{m^{p-3}}{p-2}B_{p-2}(1/m)
 \equiv\frac{\eta_m S_m}{m^2}\pmod p. \tag{7}
\]
For the last equality we apply Faulhaber's formula with exponent $p-3$. If $r=p\bmod m$ in $\{1,m-1\}$, we obtain $S_m\equiv B_{p-2}(1-r/m)/(p-2)$. Every coefficient of this Bernoulli polynomial is $p$-integral.

We construct the forms $h_k$ and signs $\lambda_k$ in the table. The last column gives the correction to $c_{k,p}$ in (6).
\begin{center}
\begin{tabular}{ccccc}\toprule
$k$ & $h_k$ & constant term in $q$ & $\lambda_k$ & $(c_{k,p}-\lambda_k)/p^2$\\\midrule
$0$ & $E-2E_{[2]}$ & $-e_m$ & $\eta_m$ & $1$\\
$b_*$ & $F-F_{[2]}/4$ & $0$ & $1$ & $\eta_m$\\
$9$ (C only) & $E+E_{[2]}/4$ & $5 e_3/4$ & $\eta_3$ & $1$\\\bottomrule
\end{tabular}
\end{center}
From now on we reduce the coefficients of these forms in $\Fp$. For $p\nmid n$, $[q^n]h_k=c_{k,n}/n^2$ by Fermat's little theorem, interchanging $d$ and $n/d$ in the divisor sum. For terms with doubled index, dividing by $(2n)^2$ introduces the factor $1/4$. For every $n\ge1$, $c_{k,pn}=\lambda_k c_{k,n}$ in $\Fp$, by separating out the divisors coprime to $p$. Hence
\[
 \boxed{\delta^2 h_k=g_k-\lambda_k g_k^p.} \tag{8}
\]
Moreover, $[q^p]h_k$ is the last column of the table reduced modulo $p$. Thus, writing $R_k(t)=\Theta h_k$ and $\alpha_k=h_k(0)$, formula (6) is equivalent to
\[
 \frac{\lambda_k p^2 W_{k,p}-1}{p^2}
 \equiv\lambda_k\big([t^p]R_k-b\,\alpha_k\big)\pmod p. \tag{9}
\]
To see this in the coordinate $t$, observe that $W_{k,p}=[t^p](1-kt)^p\Theta I_k$. At indices below $p$ in $I_k$ we can substitute $h_k-\alpha_k$ modulo $p$. At index $p$ we remove $\lambda_k q(t)^p/p^2$, whose coefficient of degree $p$ after multiplication by $(1-kt)^p\Theta$ is exactly $\lambda_k/p^2$. This leaves the last column of the table. The constant term of $I_k$ is zero and $[t^p]\Theta\equiv b$ as proved below.

\section{Comparison of poles}
\begin{lem}\label{polos}
In the preceding coordinates and normalizations we have
\[
 \boxed{\lambda_k[t^p]R_k=\lambda_0[t^p]R_0+k\lambda_k\alpha_k
 \quad\text{in }\Fp.} \tag{10}
\]
\end{lem}
\begin{proof}
Consider the normalized Eisenstein series of level one and weight $p-1$, congruent to $1$ modulo $p$ by the von Staudt--Clausen theorem. After reduction, its quotient by $\Theta^{p-1}$ gives a polynomial $H$ of degree at most $p-1$ in $t$. Indeed, the only possible pole is at $t=\infty$ and $\Theta$ has a simple zero there. Likewise, since $\psi^{p-2}=\psi$, the quotient $P_k=h_k/\Theta^{p-2}$ has degree at most $p-2$. The polynomials are $p$-integral before reduction, since we compute them at $q=0$ with $t=q+O(q^2)$ and $\Theta(0)=1$. Thus in $\Fp[[t]]$,
\[
 H=\Theta/\Theta^p,\qquad R_k=P_k/H,\qquad \mathcal L H=0.
\]
The coefficient of $t^p$ in $\Theta=H\Theta^p$ is $b$. The degree of $H$ is exactly $p-1$, since in degree $j$ the leading term of $\mathcal L(t^j)$ is $c(j+1)^2 t^{j+1}$. Moreover, $H$ does not vanish at any root of $D$. If its order there were $1\le j<p$, the leading term of $\mathcal LH$ would contain a factor $D'j^2\ne0$. At regular points the second derivative term implies that the roots are simple. These arguments hold over the algebraic closure.

For any formal $h$, we have $\mathcal L(\Theta h)=\delta^2 h/(tV)$ by the chain rule. From (8) we deduce
\[
 \mathcal L R_k=\frac1{1-kt}-
 \lambda_k\frac{t^{p-1} V^{p-1}}{(1-kt)^p}.
\]
The combination $J=(1-kt)^p\lambda_k R_k-\lambda_0 R_0$ satisfies
\[
 \mathcal LJ=\lambda_k(1-kt)^{p-1}-\lambda_0 .
\]
Any finite pole of $J$ would be simple and would be a regular point of the operator. The second derivative would give a triple pole with nonzero coefficient in $\mathcal LJ$. Since the right-hand side is polynomial, $J$ has no finite poles. Finally $R_k=O(t^{-1})$ at infinity by the degree bound for $P_k$. Hence $\deg J\le p-1$ and $[t^p]J=0$, which is (10).
\end{proof}
\markbox{The constant term $e_m$ of an Eisenstein series determines the difference between the corrections at two centers. One correction suffices to compute all the others in the same family.}

\section{Proof of both conjectures and extension to the square lattice}
The next two identities answer the questions in \cite[\S{}7]{PG07}. Let $L=\lambda_0[t^p]R_0$ and $e(k)=(\lambda_kp^2W_{k,p}-1)/p^2\bmod p$. Equations (9) and (10) state that
\[
 e(k)=L+(k-b)\lambda_k\alpha_k. \tag{11}
\]
In row C, the center $k=1$ gives Franel numbers and $\alpha_1=0$. By Theorem \ref{franel}, $L=0$. From (7) and (11) we obtain
\[
 \boxed{e(0)=3\eta_3 e_3=S_3/3,\qquad
 e(9)=6\eta_3(5e_3/4)=5S_3/6.}
\]
This proves rows C and F for every $p\ge5$, including $p=5$.

\textbf{The individual convolutions.} For $m=3$ let
\[
 X=\sum_{n=1}^{p-1}\frac{A_n B_{p-n}}{n^2},\quad
 Y=\sum_{n=1}^{(p-1)/2}\frac{A_n B_{p-2n}}{n^2},\quad
 Z=\sum_{n=1}^{(p-1)/2}\frac{B_n A_{p-2n}}{(p-2n)^2}.
\]
Since $p$ is odd, (6) gives $e(0)=\eta_3(1-X+2Y-8Z)$ and $e(9)=\eta_3(1-X-Y/4-8Z)$. Solving yields
\[
 \boxed{Y=-\frac{2\eta_3 S_3}{9},\qquad
 X+8Z=1-\frac{7\eta_3 S_3}{9}\quad\text{in }\Fp.} \tag{12}
\]
The argument using poles determines the required combination without assuming separate formulas for the sums $X,Z$.

\textbf{Level eight.} In row E, the center $k=4$ has parameters $(0,0,-16)$. If $h=(p-1)/2$, (1) reduces to a product over odd indices,
\[
 p^2 W_{4,p}=16^h\prod_{j=1}^h\frac{(2j)^2}{(2j-1)^2}
 =\frac{2^{4(p-1)}}{\binom{p-1}h^2}\equiv1\pmod{p^3}
\]
by Morley's congruence. Again $\alpha_4=0$ and $L=0$. At $k=0$ we obtain $e(0)=4\eta_4 e_4=S_4/4$, as asserted for E.

The same moment series occurs in the square lattice integral. The constant term of $(4+(X+X^{-1})(Y+Y^{-1}))^n$ is $U_n$ in E. Shifting the center by four leaves even moments $\binom{2j}j^2$ and odd moments equal to zero. This explains why the recurrence at the center splits into two products.

\section{Row B by a terminating sum}
We give a combinatorial proof of the agreement between B and C. In B set $z=t/(1-3t)$ and $\widetilde w(z)=(1-3t)w(t)$. Transforming $\mathcal L w=1$ gives
\[
 \big(\partial_z z(1+27z^3)\partial_z+54z^2\big)\widetilde w
 =\frac1{1+3z}.
\]
Thus $n^2\widetilde W_n+27(n-1)(n-2)\widetilde W_{n-3}=(-3)^{n-1}$ for $n\ge1$, with terms of nonpositive index set equal to zero. The binomial transform gives $W_p=\sum_{j=1}^p\binom pj3^{p-j}\widetilde W_j$. Terms before $p$ make no contribution after multiplication by $p^2$ and reduction modulo $p^3$.

Let $N=\lfloor p/3\rfloor$, $x=p/3$ and let $(a)_j$ denote the rising factorial. Iterating the recurrence with $\{\alpha,\beta\}=\{(1-p)/3,(2-p)/3\}$ and $\alpha=-N$ gives
\[
 p^2W_p\equiv3^{p-1}\sum_{j=0}^N
 \frac{(\alpha)_j(\beta)_j}{(1-x)_j^2}\pmod{p^3}.
\]
Write $H_j^{(s)}=\sum_{i=1}^j i^{-s}$ and $H_j=H_j^{(1)}$. We have
\[
 \frac{j!(1-2x)_j}{(1-x)_j^2}
 =\prod_{i=1}^j\left(1-\frac{x^2}{(i-x)^2}\right)
 \equiv1-x^2H_j^{(2)}\pmod{p^3}.
\]
Since $\alpha+\beta=1-2x$, applying Chu--Vandermonde to the main term and $\beta\equiv1+N\bmod p$ to the correction gives
\[
 p^2W_p\equiv\frac{(-1)^N3^{p-1}}{\prod_{i=1}^N(1-2x/i)}
 -\frac{p^2}{9}\sum_{j=0}^N(-1)^j\binom Nj\binom{N+j}jH_j^{(2)}
 \pmod{p^3}. \tag{13}
\]
The unsigned quotient equals one modulo $p^3$. Indeed, permuting the nonzero residues by $i\mapsto3i\bmod p$ and multiplying gives
\[
 1=3^{p-1}\prod_{N<i<p-N}(1-x/i)
 \prod_{p-N\le i<p}(1-2x/i).
\]
By reflection and Wolstenholme's theorem, the sums of $i^{-1},i^{-2}$ over the middle interval are $pS_3\bmod p^2,-2S_3\bmod p$. Over the tail they are $-H_N-pS_3\bmod p^2,S_3\bmod p$. Expanding $\log(1-u)\equiv-u-u^2/2\bmod p^3$, we find that the logarithm of the two products combined is $2xH_N+2x^2S_3$, the negative of the logarithm of $\prod_{i=1}^N(1-2x/i)$.

Denote the remaining sum in (13) by $T_N$ and set $a_{N,j}=(-1)^j\binom Nj\binom{N+j}j$. Then
\[
 T_N+T_{N-1}=-2/N^2,\qquad
 T_N=2(-1)^N\sum_{j=1}^N(-1)^{j-1}/j^2 .
\]
For the first identity use $a_{N,j}+a_{N-1,j}=2N a_{N,j}/(N+j)$ with the term outside the range set equal to zero. If $G_j=j^2a_{N,j}/(N+j)$, then $G_{j+1}-G_j=-N^2a_{N,j}/(N+j)$. Summation by parts gives $(2/N)\sum_{j=1}^N a_{N,j}/(N+j)=-2/N^2$, since $\sum_j a_{N,j}=(-1)^N$ by Vandermonde's identity.

On the other hand, $H_{(p-1)/2}^{(2)}\equiv0\bmod p$. The change $j=p-2i$ maps $N<i\le(p-1)/2$ to the odd integers between one and $N$. Thus the sum over odd integers is $-S_3/4$ and the alternating sum is $-3S_3/2$. Since $(-1)^N=\eta_3$, (13) gives
\[
 \eta_3p^2W_p\equiv1+p^2 S_3/3\pmod{p^3}.
\]

\section{Row D by partial fractions}
We use Apéry's rational series for $\zeta(2)$ \cite[Eq. (31)]{zud}. Let
\[
 R_n(t)=\frac{(-1)^n n!\prod_{j=1}^n(t-j)}
 {\prod_{j=0}^n(t+j)^2}
 =\sum_{k=0}^n\left(\frac{A_k}{(t+k)^2}+\frac{B_k}{t+k}\right).
\]
The coefficients, whose notation is local to this section, are
\[
 A_k=\binom nk^2\binom{n+k}k,\qquad
 B_k=A_k(3H_k-H_{n+k}-2H_{n-k}).
\]
They follow by evaluating and differentiating $(t+k)^2R_n(t)$ at $-k$. Decay at infinity gives $\sum B_k=0$. To verify the recurrence, let $Q_n(t)=-t^2+(6n+3)t+11n^2+9n+2$. Reducing to a common denominator shows that for $n\ge1$
\begin{align*}
 &(n+1)^2R_{n+1}(t)-(11n(n+1)+3)R_n(t)-n^2R_{n-1}(t)\\
 &\hspace{22mm}=Q_n(t+1)R_n(t+1)-Q_n(t)R_n(t).
\end{align*}
Since $R_n(1)=0$, the sum over $t\ge1$ satisfies (1) and has initial data $\zeta(2),3\zeta(2)-5$. Comparison with the partial fraction expansion and the irrationality of $\zeta(2)$ give
\[
 \sum_k A_k=U_n,\qquad 5W_n=\sum_{k=0}^n(A_k H_k^{(2)}+B_k H_k).
\]

For $n=p$, the interior indices have $A_k\in p^2\Zp$ and $B_k\in p\Zp$. After multiplication by $p^2$ only $k=p$ contributes modulo $p^3$. By Wolstenholme's theorem and the expansion of the blocks of length $p$,
\[
 A_p\equiv2\bmod p^3,\quad H_p=1/p+O(p^2),\quad
 H_{2p}=3/(2p)+O(p^2),\quad H_p^{(2)}=1/p^2+O(p).
\]
Hence $5p^2W_p\equiv2(1+3/2)=5\bmod p^3$. We may divide by five when $p>5$. If $p=5$, the recurrence gives $25W_5=53310076/576\equiv1\bmod125$. This completes the proof of Theorem \ref{principal}.

\section{Special values and periods of other integrals}
For the character $\psi$ of conductor $m=3,4$ and the Teichmüller character $\omega_p$, Kubota--Leopoldt interpolation gives
\[
 2e_m\equiv L_p(2,\psi\omega_p^{-1})\pmod p .
\]
Indeed, at weight $3-p$ one interpolates $-B_{p-2,\psi}/(p-2)$ with Euler factor $1-\psi(p)p^{p-3}$. Changing the weight from $3-p$ to $2$ preserves the residue by integrality of the nontrivial branch. Thus the coefficient $S_m/m$ has the same residue as $(m/2)\eta_m L_p(2,\psi\omega_p^{-1})$. The normalization for $m=3$ agrees with that of \cite{iwa}. The construction using distributions at every height is developed in \cite{PG10}.

\textbf{A family of integrals.} Let $\operatorname{CT}$ denote the average over $|X|=|Y|=1$ with respect to normalized Haar measure. For rows B, C, D, E one may take, respectively,
\begin{align*}
 \Lambda_B&=3-X-Y-(XY)^{-1},&
 \Lambda_C&=(1+X+Y)(1+X^{-1}+Y^{-1}),\\
 \Lambda_D&=(1+X)(1+Y)(1+X+Y)/(XY),&
 \Lambda_E&=4+(X+X^{-1})(Y+Y^{-1}).
\end{align*}
Rows A and F correspond to $\Lambda_C-1$ and $\Lambda_C-9$. The multinomial expansion gives $\operatorname{CT}\Lambda^n=U_n$ for all six rows \cite{beu,gor}. For every rational exponent $\nu$ and large $|x|$,
\[
 \operatorname{CT}(x-\Lambda)^{-\nu}=
 x^{-\nu}\sum_{n\ge0}\frac{(\nu)_n}{n!}U_n x^{-n}.
\]
Taking $\nu=1$ gives the generating function for the moments. Taking $\nu=1/2$ and replacing $\Lambda$ by $4\Lambda$ introduces the factor $\binom{2n}n$ of the periods studied in \cite{PG07,PG09}. The companion series is obtained by solving the inhomogeneous equation, and we may apply the same coefficientwise product of series to it. Specifically, if $\widehat W_n=\binom{2n}n W_n$, then
\[
 \lambda p^2\widehat W_p\equiv2+2p^2e\pmod{p^3}
\]
by Wolstenholme's theorem. This statement concerns the series solving the inhomogeneous equation and makes no claim about the numerical value of a specialized integral.

\section{Independent verification and scope}
We evaluated all six rows at the $78\,496$ primes $5\le p\le10^6$ on an NVIDIA GeForce RTX 3050 Laptop GPU with 6 GB of memory. The first CUDA kernel works modulo $p^3$ with $s_n=(n!)^2W_n$. It requires only a final inversion of $((p-1)!)^2$, since
\[
 s_{n+1}=(an(n+1)+b)s_n-cn^4s_{n-1}.
\]
A second kernel computes $S_3$ and $S_4$ separately, accumulating the common numerator without dividing at each step. All $470\,976$ comparisons agreed. The CPU program checks the convolutions, the transformed products, the congruence for D and the relations in the table using independent arithmetic. Through $4999$ we checked $4002$ terms by recurrence and $2001$ convolution identities.

\begin{center}
\begin{tabular}{ll}\toprule
Row & Primes in the interval with $\lambda p^2W_p\equiv1\bmod p^3$\\\midrule
A and D & all\\
B and C & $205129$\\
F & $5$ and $205129$\\
E & $149$ and $241$\\\bottomrule
\end{tabular}
\end{center}
The extra exception for F at $5$ comes from the numerator of $5/6$. These lists concern the companion solutions. For a fixed gravitational orbit, the vanishing of the defect involves additional terms depending on the parameter, as \cite{PG02} shows. The table gives no distribution law over primes.

\textbf{Background and contribution.} Zagier studied the second solutions and gave the Eichler integral for C \cite[\S{}6]{zag}. The parametrizations and methods involving modular quotients appear in \cite{beu}. For $W$, results on digit reduction modulo $p$ appear in \cite{tsu,log}. Thus the value $\lambda$ of the first residue has direct precedents. The proof for A and the reduction (6) at level six were developed in \cite{PG07}. We include them here for a self-contained treatment. The comparison of poles (10) determines the combination (12) and completes the common law for all six companion solutions.

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935024}{10.5281/zenodo.25935024}. The archive README lists the scripts and gives the commands for reproducing the checks.

\end{document}